\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Intuitionistic Propositional Logic: Heyting Algebras, Kripke Semantics, Glivenko's Theorem, and Soundness--Completeness in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{IntuitionisticLogic.lean}, namespace \texttt{IntuitionisticLogic}) unifying the proof-theoretic, relational (Kripke), and algebraic (Heyting) foundations of intuitionistic propositional logic (IPC). Starting from inductive formula syntax and an explicit Cantor-paired G\"odel encoding $\mathrm{encode} : \mathrm{Form} \to \mathbb{N}$ with left inverse $\mathrm{decode}$, we machine-check: (i) a Hilbert calculus for IPC, the Deduction Theorem, classical propositional logic (CPC) via double negation elimination, and Glivenko's theorem $\Gamma \vdash_{\mathrm{CPC}} \varphi \iff \Gamma \vdash_{\mathrm{IPC}} \neg\neg\varphi$ for arbitrary theories $\Gamma$ (establishing equiconsistency of IPC and CPC with zero axioms); (ii) Kripke semantics, monotonicity (heredity), soundness, an explicit two-world countermodel separating CPC from IPC (refuting both LEM and DNE in IPC), a prime-theory Lindenbaum extension lemma, the canonical Kripke model on prime theories, the Truth Lemma, strong Kripke completeness $\Gamma \vdash_{\mathrm{IPC}} \varphi \iff \Gamma \models_{\mathrm{K}} \varphi$, and the disjunction property of IPC via Kripke gluing; and (iii) Heyting algebras via the residuation adjunction $a \sqcap b \le c \iff a \le b \Rightarrow c$, lattice distributivity, soundness of IPC in arbitrary Heyting algebras, the Alexandroff upset algebra bridging Kripke frames and Heyting algebras, the Lindenbaum--Tarski Heyting algebra quotient, and strong algebraic completeness $\Gamma \vdash_{\mathrm{IPC}} \varphi \iff \Gamma \models_{\mathrm{H}} \varphi$ without invoking the axiom of choice. All 30 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), with 14 core results depending on no axioms at all.
\end{abstract}

\noindent\textbf{MSC2020:} 03B20, 03G25.\\
\textbf{Keywords:} intuitionistic propositional logic, Kripke semantics, Heyting algebras, Glivenko's theorem, Lindenbaum--Tarski algebra, disjunction property, soundness and completeness, Lean~4 formalization.

\section{Introduction}
Intuitionistic propositional logic (IPC) stands at the intersection of proof theory, constructive mathematics, order theory, and modal logic. Its metatheory connects three classical viewpoints on the same consequence relation: syntactic derivability in a Hilbert or natural-deduction calculus \cite{troelstra1988}, relational forcing over preordered worlds in Kripke semantics \cite{kripke1965}, and algebraic evaluation in Heyting algebras via the residuation adjunction \cite{rasiowa1963,esakia2019}.

This paper accompanies a single-file Lean~4.37.1 formalization (\texttt{IntuitionisticLogic.lean}, 1{,}325 lines, 55{,}426 bytes, namespace \texttt{IntuitionisticLogic}) with zero Mathlib or external package dependencies. Every theorem is checked directly by the Lean~4.37.1 kernel; the verbatim verification output and 30-declaration \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Formulas and Countable Enumeration}

Formulas (\texttt{Form}) are generated inductively from countably many propositional variables $p_n$ ($n \in \mathbb{N}$), falsity $\bot$, conjunction $\varphi \land \psi$, disjunction $\varphi \lor \psi$, and implication $\varphi \to \psi$. We define negation $\neg\varphi := \varphi \to \bot$, verum $\top := \bot \to \bot$, and bi-implication $\varphi \leftrightarrow \psi := (\varphi \to \psi) \land (\psi \to \varphi)$.

To drive the countable Lindenbaum extension without importing external enumeration libraries, we define the triangular numbers $\mathrm{tri}(k) = k(k+1)/2$ and the Cantor pairing function $\mathrm{pair}(a,b) = \mathrm{tri}(a+b) + b$, together with a terminating diagonal-subtraction inverse $\mathrm{unpair} : \mathbb{N} \to \mathbb{N} \times \mathbb{N}$ satisfying $\mathrm{unpair}(\mathrm{pair}(a,b)) = (a,b)$ (\texttt{unpair\_pair}) as well as coordinate bounds $\mathrm{unpair}(n)_1 \le n$ and $\mathrm{unpair}(n)_2 \le n$. Assigning residue tags modulo $5$, we set
\[
\mathrm{encode}(p_n) = 5n,\quad
\mathrm{encode}(\bot) = 1,\quad
\mathrm{encode}(\varphi \circ \psi) = 5\,\mathrm{pair}(\mathrm{encode}(\varphi),\mathrm{encode}(\psi)) + t_\circ,
\]
with $t_\land = 2$, $t_\lor = 3$, and $t_\to = 4$. The coordinate bounds guarantee well-founded recursion for $\mathrm{decode} : \mathbb{N} \to \mathrm{Form}$, yielding:

\begin{lemma}[Countable Encoding]
For every formula $\varphi$, $\mathrm{decode}(\mathrm{encode}(\varphi)) = \varphi$ (\texttt{decode\_encode}). Consequently, $\mathrm{encode}$ is injective (\texttt{encode\_injective}).
\end{lemma}

\section{Hilbert Calculi (IPC and CPC) and Glivenko's Theorem}

A \emph{theory} is a predicate $\Gamma : \mathrm{Form} \to \mathsf{Prop}$ (\texttt{Theory}). The empty theory is denoted $\emptyset$, single-formula extension by $\Gamma, \varphi := \lambda\psi.\,(\psi = \varphi) \lor \Gamma(\psi)$ (\texttt{Theory.insert}), and inclusion by $\Gamma \subseteq \Delta$ (\texttt{Theory.subset}).

\begin{definition}[Hilbert Calculi for IPC and CPC]
The intuitionistic derivability predicate $\Gamma \vdash_{\mathrm{IPC}} \varphi$ (\texttt{ProvIPC}) is inductively generated by assumptions (\texttt{ax}), modus ponens (\texttt{mp}), combinators $K$ and $S$ (\texttt{k}, \texttt{s}), conjunction introduction and left/right eliminations (\texttt{andI}, \texttt{andEL}, \texttt{andER}), disjunction left/right introductions and elimination (\texttt{orIL}, \texttt{orIR}, \texttt{orE}), and ex falso quodlibet $\bot \to \varphi$ (\texttt{efq}).

The classical calculus $\Gamma \vdash_{\mathrm{CPC}} \varphi$ (\texttt{ProvCPC}) extends IPC with the double negation elimination schema $\neg\neg\varphi \to \varphi$ (\texttt{dne}).
\end{definition}

Standard structural lemmas follow immediately by induction on derivations: monotonicity (\texttt{ProvIPC.mono}), identity $\Gamma \vdash_{\mathrm{IPC}} \varphi \to \varphi$ (\texttt{ProvIPC.id}), composition (\texttt{ProvIPC.comp}), cut (\texttt{ProvIPC.cut}), and the Deduction Theorem:
\[
\Gamma, \varphi \vdash_{\mathrm{IPC}} \psi \iff \Gamma \vdash_{\mathrm{IPC}} \varphi \to \psi
\qquad (\texttt{ProvIPC.deduction\_iff}).
\]
All of these proofs are entirely constructive and depend on zero Lean axioms.

\begin{lemma}[Double Negation Combinators in IPC]
For every theory $\Gamma$ and formulas $\varphi, \psi$:
\begin{enumerate}
\item $\Gamma \vdash_{\mathrm{IPC}} \varphi \to \neg\neg\varphi$ (\texttt{ProvIPC.dni});
\item $\Gamma \vdash_{\mathrm{IPC}} \neg\neg(\varphi \to \psi) \to (\neg\neg\varphi \to \neg\neg\psi)$ (\texttt{ProvIPC.dn\_mp});
\item $\Gamma \vdash_{\mathrm{IPC}} \neg\neg(\neg\neg\varphi \to \varphi)$ (\texttt{ProvIPC.dn\_dne}).
\end{enumerate}
\end{lemma}
\begin{proof}
Each result follows directly from \texttt{deduction}, \texttt{mp}, \texttt{k}, and \texttt{efq}. In particular, to prove (3), assume $\neg(\neg\neg\varphi \to \varphi)$: first derive $\neg\varphi$ (since assuming $\varphi$ yields $\neg\neg\varphi \to \varphi$ by $K$, a contradiction), and then derive $\neg\neg\varphi \to \varphi$ (since $\neg\neg\varphi$ together with $\neg\varphi$ yields $\bot$ and hence $\varphi$ by \texttt{efq}), contradicting the outer assumption.
\end{proof}

These three lemmas yield a remarkably direct, axiom-free proof of Glivenko's theorem \cite{glivenko1929} for arbitrary theories, bypassing the full G\"odel--Gentzen negative translation.

\begin{theorem}[Glivenko's Theorem \cite{glivenko1929}]
For every theory $\Gamma$ and every formula $\varphi$,
\[
\Gamma \vdash_{\mathrm{CPC}} \varphi \iff \Gamma \vdash_{\mathrm{IPC}} \neg\neg\varphi
\qquad (\texttt{glivenko\_theorem\_theory}).
\]
In particular, $\emptyset \vdash_{\mathrm{CPC}} \varphi \iff \emptyset \vdash_{\mathrm{IPC}} \neg\neg\varphi$ (\texttt{glivenko\_theorem}).
\end{theorem}
\begin{proof}
For the forward direction (\texttt{glivenko\_forward}), induct on $\Gamma \vdash_{\mathrm{CPC}} \varphi$: apply \texttt{dni} to assumptions and every IPC axiom, apply \texttt{dn\_mp} in the modus ponens step, and apply \texttt{dn\_dne} to \texttt{dne}. For the backward direction, embed IPC into CPC (\texttt{ipc\_to\_cpc}) and apply \texttt{dne} via modus ponens.
\end{proof}

\begin{corollary}[Equiconsistency and Classical LEM]
For every theory $\Gamma$, $\Gamma \nvdash_{\mathrm{CPC}} \bot \iff \Gamma \nvdash_{\mathrm{IPC}} \bot$ (\texttt{consistent\_cpc\_iff\_ipc}). Moreover, the Law of Excluded Middle is derivable in CPC (\texttt{cpc\_lem}: $\Gamma \vdash_{\mathrm{CPC}} \varphi \lor \neg\varphi$).
\end{corollary}
\begin{proof}
If $\Gamma \vdash_{\mathrm{CPC}} \bot$, then $\Gamma \vdash_{\mathrm{IPC}} \neg\neg\bot$ by Glivenko's theorem; applying this to $\mathrm{id} : \bot \to \bot$ yields $\Gamma \vdash_{\mathrm{IPC}} \bot$. The converse uses \texttt{ipc\_to\_cpc}. For LEM, it suffices by Glivenko to show $\Gamma \vdash_{\mathrm{IPC}} \neg\neg(\varphi \lor \neg\varphi)$, which follows in four lines via \texttt{deduction}.
\end{proof}

\section{Kripke Semantics, Completeness, and the Disjunction Property}

\begin{definition}[Kripke Frames, Models, and Forcing]
A \emph{Kripke frame} $(W, \le)$ (\texttt{KripkeFrame W}) consists of a type of worlds $W : \mathsf{Type}$ equipped with a preorder $\le$. A \emph{Kripke model} $M = (W, \le, V)$ (\texttt{KripkeModel W}) adds a hereditary atomic valuation $V : W \to \mathbb{N} \to \mathsf{Prop}$ satisfying $w \le v \land V(w, p) \implies V(v, p)$. The forcing relation $M, w \Vdash \varphi$ (\texttt{forces M w phi}) is defined recursively by:
\begin{align*}
M, w \Vdash p_n &\iff V(w, n), \\
M, w \Vdash \bot &\iff \mathsf{False}, \\
M, w \Vdash \varphi \land \psi &\iff (M, w \Vdash \varphi) \land (M, w \Vdash \psi), \\
M, w \Vdash \varphi \lor \psi &\iff (M, w \Vdash \varphi) \lor (M, w \Vdash \psi), \\
M, w \Vdash \varphi \to \psi &\iff \forall v \ge w,\;(M, v \Vdash \varphi \implies M, v \Vdash \psi).
\end{align*}
We write $M, w \Vdash \Gamma$ (\texttt{kripkeModels}) if $M, w \Vdash \varphi$ for all $\varphi \in \Gamma$, and $\Gamma \models_{\mathrm{K}} \varphi$ (\texttt{kripkeEntails}) if for all $W$, $M$, and $w$, $M, w \Vdash \Gamma$ implies $M, w \Vdash \varphi$.
\end{definition}

A straightforward induction on $\varphi$ establishes heredity (\texttt{forces\_mono}): $w \le v$ and $M, w \Vdash \varphi$ imply $M, v \Vdash \varphi$. Induction on derivations yields Kripke soundness (\texttt{kripke\_soundness}): $\Gamma \vdash_{\mathrm{IPC}} \varphi \implies \Gamma \models_{\mathrm{K}} \varphi$, depending on zero Lean axioms.

\begin{proposition}[Separation of CPC and IPC]
Using the two-world Boolean model (\texttt{twoWorldModel}) with $\mathsf{false} \le \mathsf{true}$ and $V(w, p) \iff w = \mathsf{true}$, neither the Law of Excluded Middle nor Double Negation Elimination is derivable in IPC (\texttt{not\_prov\_lem}, \texttt{not\_prov\_dne}). Hence CPC is strictly stronger than IPC (\texttt{cpc\_strictly\_stronger\_than\_ipc}).
\end{proposition}

\subsection{Prime-Theory Lindenbaum Lemma and Strong Completeness}

A theory $\Delta$ is \emph{consistent} if $\Delta \nvdash_{\mathrm{IPC}} \bot$, \emph{deductively closed} if $\Delta \vdash_{\mathrm{IPC}} \varphi \implies \varphi \in \Delta$, and \emph{prime} (\texttt{IsPrime}) if it is consistent, deductively closed, and satisfies $\varphi \lor \psi \in \Delta \implies \varphi \in \Delta \lor \psi \in \Delta$.

\begin{lemma}[Prime-Theory Lindenbaum Lemma]
If $\Gamma \nvdash_{\mathrm{IPC}} \varphi$, then there exists a prime theory $\Delta \supseteq \Gamma$ such that $\varphi \notin \Delta$ (\texttt{lindenbaum\_prime}).
\end{lemma}
\begin{proof}
Define an ascending chain $\Delta_0 := \Gamma$, setting $\Delta_{n+1} := \Delta_n \cup \{\mathrm{decode}(n)\}$ if $\Delta_n, \mathrm{decode}(n) \nvdash_{\mathrm{IPC}} \varphi$, and $\Delta_{n+1} := \Delta_n$ otherwise (\texttt{extendSeq}). Let $\Delta := \bigcup_{n \in \mathbb{N}} \Delta_n$ (\texttt{extendLimit}). By induction on derivations, any proof $\Delta \vdash_{\mathrm{IPC}} \chi$ uses only finitely many assumptions and thus descends to some finite stage $\Delta_n$ (\texttt{prov\_limit\_imp\_stage}). Since $\Delta_n \nvdash_{\mathrm{IPC}} \varphi$ for all $n$ by construction, $\Delta \nvdash_{\mathrm{IPC}} \varphi$, which implies consistency (via \texttt{efq}) and $\varphi \notin \Delta$. Maximality yields deductive closure (if $\Delta \vdash_{\mathrm{IPC}} \psi$, adding $\psi$ cannot derive $\varphi$ by \texttt{cut}, so $\psi$ is added at stage $\mathrm{encode}(\psi)+1$) and the disjunction property (if $\psi \lor \chi \in \Delta$ with $\psi, \chi \notin \Delta$, then $\Delta, \psi \vdash_{\mathrm{IPC}} \varphi$ and $\Delta, \chi \vdash_{\mathrm{IPC}} \varphi$, contradicting $\Delta \nvdash_{\mathrm{IPC}} \varphi$ via \texttt{deduction} and \texttt{orE}).
\end{proof}

\begin{definition}[Canonical Kripke Model]
Let $\mathrm{PrimeTheory} := \{\Delta : \mathrm{Theory} \mid \mathrm{IsPrime}(\Delta)\}$. The canonical Kripke model (\texttt{CanonicalModel}) has world set $\mathrm{PrimeTheory}$, accessibility $\Delta \le \Delta' \iff \Delta \subseteq \Delta'$, and atomic valuation $V(\Delta, p) \iff p \in \Delta$.
\end{definition}

\begin{theorem}[Truth Lemma and Strong Kripke Completeness \cite{kripke1965}]
\leavevmode
\begin{enumerate}
\item For every prime theory $\Delta$ and every formula $\varphi$, $\mathrm{CanonicalModel}, \Delta \Vdash \varphi \iff \varphi \in \Delta$ (\texttt{canonical\_truth\_lemma}).
\item For every theory $\Gamma$ and formula $\varphi$, $\Gamma \vdash_{\mathrm{IPC}} \varphi \iff \Gamma \models_{\mathrm{K}} \varphi$ (\texttt{kripke\_soundness\_and\_completeness}).
\end{enumerate}
\end{theorem}
\begin{proof}
The Truth Lemma proceeds by induction on $\varphi$. The $\bot$, $\land$, and $\lor$ cases follow directly from consistency, deductive closure, and primeness. For $\varphi \to \psi$, the backward direction uses heredity and closure under modus ponens; for the forward direction, argue contrapositively: if $\varphi \to \psi \notin \Delta$, then $\Delta \nvdash_{\mathrm{IPC}} \varphi \to \psi$ and hence $\Delta, \varphi \nvdash_{\mathrm{IPC}} \psi$ by \texttt{deduction\_iff}. By \texttt{lindenbaum\_prime}, there is a prime $\Delta' \supseteq \Delta \cup \{\varphi\}$ with $\psi \notin \Delta'$; by induction hypothesis, $\Delta' \Vdash \varphi$ and $\Delta' \nVdash \psi$, contradicting $\Delta \Vdash \varphi \to \psi$. Strong completeness follows immediately by applying \texttt{lindenbaum\_prime} to the assumption $\Gamma \nvdash_{\mathrm{IPC}} \varphi$.
\end{proof}

\begin{corollary}[Disjunction Property of IPC]
For all formulas $\varphi, \psi$, if $\emptyset \vdash_{\mathrm{IPC}} \varphi \lor \psi$, then $\emptyset \vdash_{\mathrm{IPC}} \varphi$ or $\emptyset \vdash_{\mathrm{IPC}} \psi$ (\texttt{ipc\_disjunction\_property}).
\end{corollary}
\begin{proof}
Suppose neither $\varphi$ nor $\psi$ is derivable from $\emptyset$. By \texttt{lindenbaum\_prime}, obtain prime theories $u_1, u_2$ with $\varphi \notin u_1$ and $\psi \notin u_2$. Restrict the canonical model to the principal upsets above $u_1$ and $u_2$, and form their disjoint union with a fresh bottom world $\mathsf{none}$ (\texttt{glueModel}). By soundness, $\mathsf{none} \Vdash \varphi \lor \psi$, so either $\mathsf{none} \Vdash \varphi$ or $\mathsf{none} \Vdash \psi$. Heredity pushes the forced disjunct into $u_1$ or $u_2$, preserving forcing across the gluing and restriction embeddings, contradicting $\varphi \notin u_1$ and $\psi \notin u_2$ via the Truth Lemma.
\end{proof}

\section{Heyting Algebras and Lindenbaum--Tarski Completeness}

\begin{definition}[Heyting Algebra]
A \emph{Heyting algebra} (\texttt{HeytingAlg H}) is a bounded lattice $(H, \le, \bot, \top, \sqcap, \sqcup)$ equipped with a binary operation $\Rightarrow$ (relative pseudocomplementation) satisfying the residuation adjunction
\[
a \sqcap b \le c \iff a \le b \Rightarrow c
\qquad (\texttt{himp\_adj}).
\]
The Heyting negation (pseudocomplement) is defined by $\neg a := a \Rightarrow \bot$ (\texttt{HeytingAlg.hneg}).
\end{definition}

From residuation alone (and zero Lean axioms), we derive the internalizations of all IPC Hilbert axioms (\texttt{himp\_k}, \texttt{himp\_s}, \texttt{himp\_andI}, \texttt{himp\_andEL}, \texttt{himp\_andER}, \texttt{himp\_orIL}, \texttt{himp\_orIR}, \texttt{himp\_orE}, \texttt{himp\_efq}), the equivalence $\top \le a \Rightarrow b \iff a \le b$ (\texttt{le\_himp\_iff\_top}), double-negation introduction $a \le \neg\neg a$ (\texttt{le\_hneg\_hneg}), and full lattice distributivity $a \sqcap (b \sqcup c) = (a \sqcap b) \sqcup (a \sqcap c)$ (\texttt{dist\_inf\_sup}).

Given an environment $\rho : \mathbb{N} \to H$, formula evaluation $\mathrm{eval}^A_\rho(\varphi) \in H$ (\texttt{evalH}) interprets connectives by their corresponding Heyting operations. We define algebraic consequence $\Gamma \models_{\mathrm{H}} \varphi$ (\texttt{heytingEntails}) to hold when every $H$, $A$, and $\rho$ satisfying $\top \le \mathrm{eval}^A_\rho(\psi)$ for all $\psi \in \Gamma$ also satisfies $\top \le \mathrm{eval}^A_\rho(\varphi)$, and validity (\texttt{heytingValid}) as $\forall H\, A\, \rho,\;\mathrm{eval}^A_\rho(\varphi) = \top$.

\begin{proposition}[Alexandroff Upset Algebra]
For any Kripke frame $F = (W, \le)$, the upward-closed subsets of $W$ (\texttt{Upset F}) form a Heyting algebra (\texttt{UpsetAlg F}) under inclusion, intersection, union, and
\[
S \Rightarrow T := \{w \in W : \forall v \ge w,\;(v \in S \implies v \in T)\}.
\]
Under the valuation $p_n \mapsto \{w : V(w, n)\}$, membership in $\mathrm{eval}^{\mathrm{UpsetAlg}(F)}(\varphi)$ coincides identically with Kripke forcing $M, w \Vdash \varphi$ (\texttt{evalH\_upset\_eq\_forces}).
\end{proposition}

\begin{theorem}[Lindenbaum--Tarski Algebra and Strong Algebraic Completeness \cite{rasiowa1963}]
For any theory $\Gamma$, define provable equivalence $\varphi \approx_\Gamma \psi := (\Gamma \vdash_{\mathrm{IPC}} \varphi \to \psi) \land (\Gamma \vdash_{\mathrm{IPC}} \psi \to \varphi)$ (\texttt{ProvEquiv}).
\begin{enumerate}
\item The quotient $\mathrm{Form}/{\approx_\Gamma}$ (\texttt{LindenbaumQuot}) carries a Heyting algebra structure (\texttt{LindenbaumAlg}) ordered by $[\varphi] \le [\psi] \iff \Gamma \vdash_{\mathrm{IPC}} \varphi \to \psi$, with operations lifted directly from the syntactic connectives.
\item Under the canonical assignment $p_n \mapsto [p_n]$, evaluation is the quotient map: $\mathrm{eval}^{\mathrm{LindenbaumAlg}(\Gamma)}(\varphi) = [\varphi]$ (\texttt{evalH\_lindenbaum}).
\item For every theory $\Gamma$ and formula $\varphi$, $\Gamma \vdash_{\mathrm{IPC}} \varphi \iff \Gamma \models_{\mathrm{H}} \varphi$ (\texttt{heyting\_soundness\_and\_completeness}), and $\varphi$ is valid in all Heyting algebras iff $\emptyset \vdash_{\mathrm{IPC}} \varphi$ (\texttt{heyting\_valid\_completeness}).
\end{enumerate}
\end{theorem}
\begin{proof}
Well-definedness of the quotient order and connectives follows from composition, \texttt{deduction}, and the IPC introduction/elimination rules; the residuation law reduces directly to the equivalence $\Gamma \vdash_{\mathrm{IPC}} (\varphi \land \psi) \to \chi \iff \Gamma \vdash_{\mathrm{IPC}} \varphi \to (\psi \to \chi)$. Soundness (\texttt{heyting\_soundness}) is an induction on $\Gamma \vdash_{\mathrm{IPC}} \varphi$. For completeness (\texttt{heyting\_completeness}), instantiate $\Gamma \models_{\mathrm{H}} \varphi$ at $\mathrm{LindenbaumAlg}(\Gamma)$ with the canonical assignment: each $\psi \in \Gamma$ satisfies $\Gamma \vdash_{\mathrm{IPC}} \top \to \psi$, so \texttt{evalH\_lindenbaum} yields $\Gamma \vdash_{\mathrm{IPC}} \top \to \varphi$, and modus ponens with $\top$ gives $\Gamma \vdash_{\mathrm{IPC}} \varphi$. Notably, this completeness proof uses only \texttt{propext} and \texttt{Quot.sound}, avoiding \texttt{Classical.choice} altogether.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{IntuitionisticLogic.lean} (1{,}325 lines, 55{,}426 bytes) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}s, and zero custom axioms. Table~\ref{tab:axioms} summarizes the 30-declaration \texttt{\#print axioms} audit archived verbatim in \texttt{anc/verification.log}: 14 core results depend on no axioms whatsoever, 4 depend only on \texttt{propext}, 5 depend only on \texttt{propext} and \texttt{Quot.sound}, and 7 use the standard triple \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Cantor decode/encode & \texttt{decode\_encode} & \texttt{propext, Classical.choice, Quot.sound} \\
Deduction Theorem & \texttt{ProvIPC.deduction\_iff} & \emph{none} \\
Double negation intro. & \texttt{ProvIPC.dni} & \emph{none} \\
Double-negated MP & \texttt{ProvIPC.dn\_mp} & \emph{none} \\
Double-negated DNE & \texttt{ProvIPC.dn\_dne} & \emph{none} \\
Glivenko (forward) & \texttt{glivenko\_forward} & \emph{none} \\
Glivenko (arbitrary $\Gamma$) & \texttt{glivenko\_theorem\_theory} & \emph{none} \\
Glivenko (empty $\Gamma$) & \texttt{glivenko\_theorem} & \emph{none} \\
Equiconsistency & \texttt{consistent\_cpc\_iff\_ipc} & \emph{none} \\
Classical LEM & \texttt{cpc\_lem} & \emph{none} \\
Kripke heredity & \texttt{forces\_mono} & \emph{none} \\
Kripke soundness & \texttt{kripke\_soundness} & \emph{none} \\
LEM unprovable in IPC & \texttt{not\_prov\_lem} & \texttt{propext} \\
DNE unprovable in IPC & \texttt{not\_prov\_dne} & \texttt{propext} \\
CPC strictly stronger & \texttt{cpc\_strictly\_stronger\_than\_ipc} & \texttt{propext} \\
Prime Lindenbaum lemma & \texttt{lindenbaum\_prime} & \texttt{propext, Classical.choice, Quot.sound} \\
Canonical Truth Lemma & \texttt{canonical\_truth\_lemma} & \texttt{propext, Classical.choice, Quot.sound} \\
Kripke completeness & \texttt{kripke\_completeness} & \texttt{propext, Classical.choice, Quot.sound} \\
Kripke sound.\ \& compl. & \texttt{kripke\_soundness\_and\_completeness} & \texttt{propext, Classical.choice, Quot.sound} \\
Disjunction property & \texttt{ipc\_disjunction\_property} & \texttt{propext, Classical.choice, Quot.sound} \\
Heyting distributivity & \texttt{HeytingAlg.dist\_inf\_sup} & \emph{none} \\
Algebraic DNI & \texttt{HeytingAlg.le\_hneg\_hneg} & \emph{none} \\
Heyting soundness & \texttt{heyting\_soundness} & \texttt{propext} \\
Upset algebra bridge & \texttt{evalH\_upset\_eq\_forces} & \texttt{propext, Quot.sound} \\
Lindenbaum evaluation & \texttt{evalH\_lindenbaum} & \texttt{propext, Quot.sound} \\
Heyting completeness & \texttt{heyting\_completeness} & \texttt{propext, Quot.sound} \\
Heyting sound.\ \& compl. & \texttt{heyting\_soundness\_and\_completeness} & \texttt{propext, Quot.sound} \\
Heyting validity compl. & \texttt{heyting\_valid\_completeness} & \texttt{propext, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Representative entries from the Lean~4.37.1 kernel axiom audit of \texttt{IntuitionisticLogic.lean} (namespace \texttt{IntuitionisticLogic}; full 30-declaration log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).


\begin{thebibliography}{9}
\bibitem{glivenko1929}
V. Glivenko, ``Sur quelques points de la logique de M. Brouwer,'' \emph{Acad. Roy. Belg. Bull. Cl. Sci.} (5) \textbf{15} (1929), 183--188.
\bibitem{kripke1965}
S.~A. Kripke, ``Semantical analysis of intuitionistic logic~I,'' in \emph{Formal Systems and Recursive Functions}, Studies in Logic and the Foundations of Mathematics, vol.~40, North-Holland, 1965, pp.~92--130.
\bibitem{rasiowa1963}
H. Rasiowa and R. Sikorski, \emph{The Mathematics of Metamathematics}, Monografie Matematyczne, vol.~41, PWN, Warsaw, 1963.
\bibitem{troelstra1988}
A.~S. Troelstra and D. van Dalen, \emph{Constructivism in Mathematics: An Introduction}, Vol.~I, Studies in Logic and the Foundations of Mathematics, vol.~121, North-Holland, 1988.
\bibitem{esakia2019}
L. Esakia, \emph{Heyting Algebras: Duality Theory}, Trends in Logic, vol.~50, Springer, 2019.
\bibitem{moura2021}
L. de Moura and S. Ullrich, ``The Lean 4 Theorem Prover and Programming Language,'' in \emph{CADE 28}, LNCS 12699, Springer, 2021, pp.~625--635.
\end{thebibliography}
\end{document}